\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Number Fields Generated by Random Polynomials}}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title[Number fields generated by random polynomials]{Number Fields Generated by Random Polynomials}
\author{Luca Blanchi}
\date{December 26, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}

\begin{abstract}
How many number fields are generated by roots of monic irreducible polynomials of degree $n$ with coefficients in $\{0,1\}$ or in $\{-1,1\}$? Each family gives asymptotically $2^{n-2}$ isomorphism classes. Almost all these classes in both families can be represented simultaneously by linearly disjoint fields.

The key is a rigidity theorem for random monic polynomials with independent bounded integer coefficients, a fixed nonzero constant term and uniformly nondegenerate interior coefficients. With high probability, if the polynomial is irreducible and $\alpha$ is a root, every algebraic integer generating $\mathbb Q(\alpha)$ whose minimal polynomial has coefficient height at most $c\sqrt n$ belongs to $\{\pm\alpha,\pm\alpha^{-1}\}$. A height inequality forces multiplicative dependence. We use reduction modulo primes to exclude proper powers up to sign and estimates on the unit circle to rule out higher powers of $\alpha$.
\end{abstract}
\maketitle

\section{Introduction}
A polynomial and its reciprocal generate the same field when we replace a nonzero root by its inverse. For a Littlewood polynomial, negating the root also preserves the coefficient alphabet. We show that these symmetries account for almost all coincidences between the fields in two natural families.

For monic irreducible $U$ write $K_U=\mathbb Q[x]/(U)$. Let $\mathcal B_n$ consist of monic binary polynomials of degree $n$ with constant term one, and $\mathcal L_n$ of monic Littlewood polynomials of degree $n$ with constant term $1$ or $-1$. The coefficient sets are $\{0,1\}$ and $\{-1,1\}$, respectively. For $\mathcal C=\mathcal B_n,\mathcal L_n$, write $I_{\mathcal C}$ for the number of irreducible members and $N_{\mathcal C}$ for the number of isomorphism classes of their fields $K_U$. We normalize all polynomials to be monic.

\begin{theorem}\label{rootfields}
Put $Y=\sqrt n/\log n$. Up to $O(2^n e^{-cY})$ exceptions among the irreducible polynomials in the union, the isomorphism class of $K_U$ determines the family and the polynomial up to the symmetries above. In particular,
\[
 N_{\mathcal B_n}=\tfrac12 I_{\mathcal B_n}+O(2^n e^{-cY}),\qquad
 N_{\mathcal L_n}=\tfrac14 I_{\mathcal L_n}+O(2^n e^{-cY}).
\]
Both counts are asymptotic to $2^{n-2}$. One can choose $(1-o(1))2^{n-2}$ polynomials from each family simultaneously, each with Galois group $S_n$, such that the fields generated by one root of each are jointly linearly disjoint over $\mathbb Q$.
\end{theorem}

Arango-Pi\~neros et al.\ \cite[Theorems 1.1 and 1.2]{Count} count fields of fixed degree as the height of a defining polynomial grows. They show that almost all irreducible binary forms in their range are determined by the field up to rational projective equivalence. Here the degree grows and the coefficients lie in a fixed alphabet. Only the symmetries above survive for almost all polynomials.

The error terms compare field counts with counts of \emph{irreducibles}. For Littlewood polynomials one can therefore use the reducibility estimates of \cite{Little}. For example, in the binary case inserting the expansion of \cite[Remark 3.4]{Kog} (see also \cite[Theorem 1]{Binary}) gives
\[
 N_{\mathcal B_n}=2^{n-2}\left(1-\sqrt{\frac{2}{\pi n}}
 -\frac{4(1+\sqrt3)}{\pi n}+O(n^{-3/2})\right).
\]

Here and below, linear disjointness concerns the fields of degree $n$. Their normal closures may share quadratic subfields. In Section~\ref{disjoint} we also obtain joint linear disjointness after discarding a vanishing fraction of any prescribed family of distinct bounded perturbations of a single random polynomial.

\subsection{Generators of small height}
The coefficient height $H(U)$ of a polynomial is the largest absolute value of its coefficients. The competing generator need not come from either alphabet.

Fix an integer $H\ge1$ and $0<\tau\le 2H/(2H+1)$. Let
\[
 P(x)=x^n+\sum_{j=1}^{n-1}\xi_j x^j+a_0,\qquad
 a_0\in\mathbb Z,\quad 0<|a_0|\le H,
\]
where the $\xi_j$ are independent with laws $\mu_j$ on $[-H,H]\cap\mathbb Z$ satisfying $\|\mu_j\|_\infty\le1-\tau$. Both $a_0$ and the laws may vary with $n$.

\begin{theorem}\label{onesided}
There are constants $b_0,c>0$ depending only on $H,\tau$ such that, outside an event of probability $O_{H,\tau}(e^{-cY})$, the following holds. If $P$ is irreducible and $\alpha$ is a root, every algebraic integer $\beta$ generating $\mathbb Q(\alpha)$ whose minimal polynomial has coefficient height at most $b_0\sqrt n$ belongs to $\{\pm\alpha,\pm\alpha^{-1}\}$.
\end{theorem}

Dimitrov \cite{Dim} used the height bound of Amoroso and David to study the degree of the compositum of two fields generated by roots of small-coefficient polynomials. His question concerns the worst case for multiplicatively independent roots. Here we study the typical case of two generators of the same field. The height bound forces multiplicative dependence. To recover the generator we must also exclude proper powers.

There are two ways a multiplicative relation can give an unexpected generator. The root $\alpha$ might itself be a proper power up to sign, or some higher power of $\alpha$ might still have small coefficient height. We exclude the first possibility by counting roots modulo primes and the second by estimating the polynomial on the unit circle.

For rigidity we need only the modular estimate of \cite[Lemma 2.1]{Gal}. The count and the choice of representatives also use \cite[Corollary 1.2]{Irr} and \cite[Theorem 1.1]{Gal}, respectively. All three inputs have proofs independent of the extended Riemann hypothesis.

\section{Multiplicative dependence}

Let $U$ be a monic irreducible integer polynomial of degree $n$ and height at most $H$, with a nontorsion root $\alpha$, and write $K=\mathbb Q(\alpha)$. Write $M(U)$ for the Mahler measure of $U$. For the absolute logarithmic Weil height,
\[
 h(\alpha)=n^{-1}\log M(U)\le n^{-1}\log(H\sqrt{n+1}).
\]
If $\beta\in K^\times$ is multiplicatively independent of $\alpha$, apply Pontreau \cite[Corollaire I.1]{Pont} to the pair $(\alpha,\beta)$ with the transposition of the two coordinates. Since $\mathbb Q(\alpha,\beta)=K$, squaring the bound for the geometric mean gives
\begin{equation}\label{heightgap}
 h(\alpha)h(\beta)\gg\frac{1}{n\log^{26}(3n)}.
\end{equation}
Thus every $\beta\in K^\times$ of height at most $c_H/\log^{27}n$ is multiplicatively dependent on $\alpha$. This includes every root in $K$ of a monic irreducible integer polynomial of degree $n$ and coefficient height at most $\exp(c'_H n/\log^{27} n)$, for sufficiently small $c'_H>0$ and sufficiently large $n$.

\section{Excluding proper powers}
Set $d=n-1$ and $X=\sqrt d/\log d$. We use the same second moment estimate twice, first to exclude roots of unity in the root field and then to exclude proper powers.

For each prime $e^X/2<p\le e^X$ there is a set $\mathcal A_p\subseteq\mathbb F_p^\times$ omitting at most $60Xe^{X/10}$ residues from $\mathbb F_p$. For any $S_p\subseteq\mathcal A_p$, let $B_p$ count the distinct roots of $P$ in $S_p$ and put $b_p=|S_p|/p$. Then
\[
 \mathbb E B_p=b_p+O(e^{-cX}),\qquad
 \mathbb E B_pB_q=b_pb_q+O(e^{-cX})\quad(p\ne q).
\]
Indeed, apply \cite[Lemma 2.1]{Gal} with one coordinate at each prime and zero targets, summing over $S_p$ or $S_p\times S_q$. These estimates precede any conditioning on irreducibility.

Suppose that on a set of $J\ge e^X n^{-O(1)}$ such primes we have $b_p\ge1/3$. The variance of $J^{-1}\sum_p B_p$ is $O(e^{-cX}+n^2/J)$, using $B_p\le n$ on the diagonal. Thus except with probability $O(e^{-c'X})$ this average exceeds $1/4$. For irreducible $P$, at most $O_H(n\log n/X)$ of these primes divide its discriminant, by Hadamard's inequality on the Sylvester matrix. Their contribution is $o(1)$. At any remaining prime a root counted by $B_p$ lifts to an embedding $\mathbb Q(\alpha)\hookrightarrow\mathbb Q_p$ sending $\alpha$ to a unit with residue in $S_p$.

\begin{lemma}\label{powerfree}
Except on an event of probability $O(e^{-cY})$, if $P$ is irreducible and $\alpha$ is a root, then $K=\mathbb Q(\alpha)$ has no roots of unity other than $\pm1$, and
\[
 \alpha\notin \{\pm\gamma^\ell:\gamma\in K^\times,\ \ell\text{ prime}\}.
\]
\end{lemma}

\begin{proof}
If $K$ contains a root of unity other than $\pm1$, it contains one of order $t$ with $t=4$ or $t$ an odd prime at most $n+1$. For each such $t$ take $p\equiv-1\pmod t$ and $S_p=\mathcal A_p$. There are $\gg e^X/(X\varphi(t))$ such primes in our interval by Siegel--Walfisz \cite[Corollary 11.21]{MV}, uniformly since $t\le (X-\log 2)^3$ for large $n$. An embedding into $\mathbb Q_p$ is impossible, as reduction preserves order on roots of unity of order prime to $p$, and $t\nmid p-1$. The preceding estimate summed over $t$ costs $O(e^{-cY})$, since $X\sim Y$.

Since $n>1$, $\alpha$ is now nontorsion. If $\alpha=\pm\gamma^\ell$, then
\[
 \ell h(\gamma)=h(\alpha)=n^{-1}\log M(P)
 \le n^{-1}\log(H\sqrt{n+1}).
\]
As $\gamma$ is nontorsion of degree at most $n$, Dobrowolski's bound \cite{Dob} gives $h(\gamma)\gg 1/(n\log^3 n)$. Thus $\ell\ll_H\log^4 n$.

For each such $\ell$ take $p\equiv1\pmod{2\ell}$. Again Siegel--Walfisz gives $\gg e^X/(X\varphi(2\ell))$ primes. Put
\[
 S_p=\mathcal A_p\setminus(\mathbb F_p^\times)^\ell,\qquad
 b_p=1-1/\ell+O(Xe^{-9X/10}).
\]
Since $-1$ is an $\ell$th power modulo $p$, an embedding sending $\alpha$ to a unit with residue in $S_p$ rules out $\alpha=\pm\gamma^\ell$ in $K$. Sum the exceptional probabilities over $\ell$.
\end{proof}

\section{Heights of powers}

For a monic polynomial $P$ with roots $\alpha_i$ put
$P_{[m]}(x)=\prod_i(x-\alpha_i^m)$.

\begin{lemma}\label{powerheight}
For $2\le L\le C\log^4 n$, except with probability $O(\exp(-cn/L^6))$,
\[
 H(P_{[m]})\ge \frac{(b\sqrt n/L)^m}{\sqrt{2(n+1)}}\qquad (2\le m\le L)
\]
for a constant $b>0$ depending only on $H,\tau$.
\end{lemma}
\begin{proof}
Uniformly for $|z|=1$ and $T\ge1$,
$\Pr(|P(z)|\le 2T)\ll_{H,\tau}T/\sqrt n$.
Indeed, for at least half the interior indices the same projection, real or imaginary, of $z^j$ has modulus at least $1/\sqrt2$. Each coefficient law contains a fair two-point component of weight bounded below in terms of $H,\tau$. Except with exponentially small probability at least $c n$ such components are selected independently. Condition on these choices and all other coefficients. Orient the bits so each increment in the chosen projection is at least $1/\sqrt2$. The subsets giving a sum in an interval of length $1/2$ form an antichain, of probability $O(n^{-1/2})$ by Sperner's theorem. Cover the target interval by $O(T)$ such intervals.

Let $\mu$ be normalized arc length, $T=b\sqrt n/L$, and
\[
 F(P)=\left\|(1-|P|/(2T))_+\right\|_{L^2(\mu)} .
\]
Then $\mathbb E F^2\ll b/L$, so for small $b$ the set $\mathcal D=\{F\le1/(8\sqrt L)\}$ has probability at least $1/2$. By Parseval,
$|F(P)-F(V)|\le H\sqrt{d_{\mathrm{Ham}}(P,V)}/T$
for two realizations. Thus $F(P)>1/(4\sqrt L)$ requires Hamming distance $\gg n/L^3$ from $\mathcal D$. This distance changes by at most one per coefficient and is zero with probability at least $1/2$. The lower tail in the bounded differences inequality gives mean $O(\sqrt n)$, and the upper tail gives the asserted exception.

Otherwise $\mu\{|P|\le T\}\le4F^2\le1/(4L)$. For each $m\le L$, on a set of measure at least $3/4$ all $m$ rotated values in
\[
 |P_{[m]}(z^m)|=\prod_{\zeta^m=1}|P(\zeta z)|
\]
exceed $T$. Since $z\mapsto z^m$ preserves $\mu$, Parseval gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{onesided}]
Apply Lemma~\ref{powerfree}. By \eqref{heightgap} the images of $\alpha,\beta$ modulo $\{\pm1\}$ generate a torsion-free group of rank one. The image of $\alpha$ generates it, since any larger index would make $\alpha$ a prime power up to sign. Hence $\beta=\pm\alpha^k$ for a nonzero integer $k$. Negative exponents require $\alpha$ to be a unit by integrality. In that case inversion preserves coefficient height by reversal. Thus the height in question is $H(P_{[|k|]})$, since $\beta$ has degree $n$. As $|k|h(\alpha)=h(\beta)\ll\log n/n$, Dobrowolski gives $|k|\ll\log^4 n$. Apply Lemma~\ref{powerheight} first with $L=2$ and then with $L=\lceil C\log^4 n\rceil$. The first bound excludes $|k|=2$ for small $b_0$, and the second exceeds $b_0\sqrt n$ already at $m=3$ and increases thereafter.
\end{proof}

\section{Counting fields and proving disjointness}\label{disjoint}
For the transition from individual fields to composita we use the following observation.

\begin{lemma}\label{product}
Let $s$ irreducible polynomials of degree $n\ge7$ have pairwise nonisomorphic root fields and individual Galois groups containing $A_n$. Their joint Galois group contains $A_n^s$. In particular any choice of one root from each polynomial generates a field of degree $n^s$.
\end{lemma}
\begin{proof}
Let $G$ act on the $s$ root sets. Its commutator subgroup projects onto $A_n$ in every coordinate. If it is a proper subgroup of $A_n^s$, two of its projections agree up to an automorphism of $A_n$. Indeed, take a minimal set of coordinates on which the projection is not full. The kernel of projection onto all but the last is normal in the last factor and cannot be the whole factor. It is therefore trivial. The last coordinate is then a surjective homomorphism from a product of simple groups to $A_n$, so factors through one coordinate.

Every automorphism of $A_n$ is induced by a permutation for $n\ge7$. After relabeling, the two projections agree on the commutator subgroup. By normality, each element of $G$ induces the same conjugation on the two copies of $A_n$. Since the centralizer of $A_n$ in $S_n$ is trivial, the two actions of $G$ agree. Corresponding roots have the same stabilizer and hence generate the same field, a contradiction. Finally $A_n^s$ acts transitively on the Cartesian product of the root sets, so the orbit of each tuple has size $n^s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rootfields}]
Apply Theorem~\ref{onesided} to uniform samples, separately for either constant sign in $\mathcal L_n$. Outside $O(2^n e^{-cY})$ exceptions among the irreducibles, every representative of the same field in either family is obtained by inversion or negation of the root, or both, or neither.

For binary polynomials negation of the root can preserve the alphabet only if all odd coefficients vanish. Inversion gives the reciprocal. For Littlewood polynomials all four operations preserve the family. A coincidence under reversal or reversal combined with negation determines one half of the coefficients from the other half. Hence at most $O(2^{n/2+O(1)})$ polynomials have a smaller orbit. A binary polynomial in a Littlewood orbit must have every coefficient one. Discard all symmetry orbits meeting the exceptional set, increasing its size by at most a factor of four. Counting the remaining orbits gives the two estimates. The irreducibility estimate in \cite[Corollary 1.2]{Irr} gives the leading terms since $|\mathcal B_n|=2^{n-1}$ and $|\mathcal L_n|=2^n$.

Keep one representative of each remaining orbit with group $S_n$. By \cite[Theorem 1.1]{Gal} this discards at most $O(2^n/\log n)$ further polynomials. Apply Lemma~\ref{product} to the two families together. Only the assertion about the individual groups being symmetric needs the ramification estimate in \cite{Gal}. For disjointness alone, containment of $A_n$ suffices.
\end{proof}

\subsection{Arbitrary families of shifts}
Let $R_1,\ldots,R_m$ be distinct deterministic integer polynomials of degree less than $n$ and height at most $H$, with $a_0+R_i(0)\ne0$. Put $P_i=P+R_i$. The family is chosen before sampling $P$ and may include all admissible shifts.

\begin{corollary}\label{manyshifts}
With probability tending to one, one can retain a set $I$ of $(1-o(1))m$ indices such that each $P_i$ retained has Galois group $S_n$ and the joint Galois group contains $A_n^{|I|}$. In particular the fields generated by one root of each retained polynomial are jointly linearly disjoint. The expected number of deletions required is $O_{H,\tau}(m/\log n)$, uniformly in the choice of the family.
\end{corollary}

The order of choice matters. If $a_0=1$, the single shift $R=x^n+1-P$ chosen after observing $P$ leaves a polynomial with abelian Galois group.

\begin{proof}
Discard the exceptions to \cite[Theorem 1.1]{Gal} and Theorem~\ref{onesided} with height bound $2H$. This costs $O_{H,\tau}(m/\log n)$ indices in expectation. For large $n$, any two remaining polynomials with isomorphic root fields are related by negation of the root, inversion or both. We count all pairs related by these symmetries before any deletions.

Write $\xi$ for the interior coefficient vector of $P$. Let $S_c$ consist of the interior vectors of the shifts for which $P_i(0)=c$. Negation sends $c$ to $(-1)^nc$ and acts on interior vectors by $x_k\mapsto(-1)^{n+k}x_k$. Inversion requires $|c|=1$, preserves $c$ and sends $x_k$ to $cx_{n-k}$. Fix a symmetry, with action $c\mapsto c'$ and signed permutation $T$ on the interior. For $s\in S_c$ and $t\in S_{c'}$ the required equality is $\xi+t=T(\xi+s)$. Thus the expected number of matches from $S_c$ is
\[
 \langle\mathbf1_{S_c},K\mathbf1_{S_{c'}}\rangle,\qquad
 K(s,t)=\Pr\{t=Ts+(T-\mathrm{Id})\xi\},
\]
where $K$ acts on the integer box $[-H,H]^{n-1}$.

By independence, $K$ is a tensor product over the singletons and pairs of the underlying permutation. Consider one block, using the same notation on it. Extend a function $f$ on the block by zero to the integer lattice. For $Z=(T-\mathrm{Id})\xi$ the operator $K$ is the restriction of the average of the isometries $U_Z f(s)=f(Ts+Z)$. If $T\ne\mathrm{Id}$, conditioning on all but one coordinate corresponding to a nonzero column of $T-\mathrm{Id}$ shows that each atom of $Z$ is at most $1-\tau$.

Put $L=2H+1$. For $z\ne z'$ the translates of $f$ by $0$ and $L(z-z')$ have disjoint supports. Telescoping over $L$ steps gives
$L\|U_z f-U_{z'} f\|_2\ge\sqrt2\|f\|_2$.
For an independent copy $Z'$ the variance identity now gives, on each nonidentity block,
\[
 \|Kf\|_2^2\le\|f\|_2^2-\tfrac12\mathbb E\|U_Zf-U_{Z'}f\|_2^2
 \le (1-\tau/L^2)\|f\|_2^2 .
\]
Each symmetry has at least $\lfloor(n-1)/2\rfloor$ nonidentity blocks. Hence the full operator has norm $O(e^{-\delta n})$ for some $\delta>0$. Since $c\mapsto c'$ is injective, $\sum_c\sqrt{|S_c||S_{c'}|}\le m$. Summing over the three symmetries costs $O(m e^{-\delta n})$ matches in expectation. Delete one index per remaining collision and apply Lemma~\ref{product} and Markov's inequality.
\end{proof}

\section{Nonunit constant terms}
For nonunits the norm can sometimes replace both probabilistic arguments. Retain the notation of Section~2 and suppose that $\beta$ satisfies the height bound there.

Suppose $|U(0)|>1$ and $|N_{K/\mathbb Q}(\beta)|=|U(0)|$. Taking absolute norms in $\alpha^u\beta^v=1$ gives $u+v=0$, so $\beta/\alpha$ is a root of unity. In odd degree $K$ has a real embedding. Hence if both minimal polynomials have the same constant term, they coincide: negation would change its sign. Another example, valid in both parities, is the family
\[
 x^n+\sum_{j=1}^{n-1}\varepsilon_jx^j-2,\qquad \varepsilon_j\in\{0,1\}.
\]
Each polynomial has a positive real root. Negation either leaves the monic polynomial unchanged or takes it out of the family. Thus for all sufficiently large $n$ distinct irreducible members give nonisomorphic fields.

\begin{proposition}\label{subfieldnorm}
Suppose $|U(0)|>1$, the only roots of unity in $K$ are $\pm1$, and $U\notin\mathbb Z[x^j]$ for any $j\ge2$. Every proper subfield $F$ of $K$ has degree $O_H(\log^{28}n)$ over $\mathbb Q$. For large $n$ there is a unique largest proper subfield.
\end{proposition}
\begin{proof}
Put $d=[F:\mathbb Q]$, $e=n/d$ and $\beta=N_{K/F}(\alpha)$. If $\alpha^u\beta^v=1$ nontrivially, absolute norms give $u+ev=0$, hence $\beta=\pm\alpha^e$. Then $\alpha^e\in F$ and the minimal polynomial over $F$ is $x^e-\alpha^e$ by degree. Multiplication over the embeddings of $F$ gives $U\in\mathbb Z[x^e]$, a contradiction. Thus \eqref{heightgap} applies. Since $h(\beta)\le e h(\alpha)$, we get $d\ll\log^2 M(U)\log^{26}(3n)$. The compositum of any two proper subfields has degree $O_H(\log^{56}n)<n$ for large $n$. Iterating over the finitely many subfields proves the assertion.
\end{proof}

If $|U(0)|$ is not a perfect power, $\beta$ generates $F$: its absolute norm from $F$ is $|U(0)|$, a $[F:\mathbb Q(\beta)]$th power. In this case the minimal polynomial of $\beta$ has Mahler measure at most $M(U)$ by the same height inequality.


\begin{thebibliography}{BKK}
\raggedright

\bibitem[AGL]{Count} S. Arango-Pi\~neros, F. Gundlach, R. J. Lemke Oliver, K. J. McGown, W. Sawin, A. Serrano L\'opez, A. Shankar and I. Varma, \href{https://arxiv.org/abs/2602.06943}{Counting number fields of fixed degree by their smallest defining polynomial}, arXiv:2602.06943 (2026).

\bibitem[BB]{Binary} L. Blanchi, \href{https://hexagonmath.org/2612.02896}{Irreducibility and autocorrelation of biased random binary polynomials}, Hexagon 2612.02896 (2026).

\bibitem[BG]{Gal} L. Blanchi, \href{https://hexagonmath.org/2612.08103}{Galois groups of random polynomials and their simultaneous perturbations}, Hexagon 2612.08103 (2026).

\bibitem[BI]{Irr} L. Blanchi, \href{https://hexagonmath.org/2612.08096}{Factorization and autocorrelation of random polynomials with bounded coefficients}, Hexagon 2612.08096 (2026).

\bibitem[BL]{Little} L. Blanchi, \href{https://hexagonmath.org/2612.02151v1}{Irreducibility of random Littlewood polynomials}, Hexagon 2612.02151v1 (2026).

\bibitem[Dim]{Dim} V. Dimitrov, \href{https://mathoverflow.net/q/315708}{Independence of number fields generated by roots of Littlewood polynomials}, MathOverflow, question 315708 (2018).

\bibitem[Dob]{Dob} E. Dobrowolski, \href{https://doi.org/10.4064/aa-34-4-391-401}{On a question of Lehmer and the number of irreducible factors of a polynomial}, Acta Arith. 34 (1979), 391--401.

\bibitem[Kog]{Kog} C. Kogler, \href{https://arxiv.org/abs/2609.26771v2}{The Odlyzko--Poonen conjecture on irreducibility of random polynomials}, arXiv:2609.26771v2 (2026).

\bibitem[MV]{MV} H. L. Montgomery and R. C. Vaughan, Multiplicative Number Theory I: Classical Theory, Cambridge University Press, 2007.

\bibitem[P]{Pont} C. Pontreau, \href{https://doi.org/10.4064/aa120-1-1}{Minoration effective de la hauteur des points d'une courbe de $\mathbb G_m^2$ d\'efinie sur $\mathbb Q$}, Acta Arith. 120 (2005), 1--26.
\end{thebibliography}
\end{document}